%% file: main.tex
\documentclass[11pt,a4paper]{article}
\def\notetitle{Vanishing first-homology torsion growth in a normal tower of a closed three-manifold}
\def\noteheader{A closed double and a normal tower}
\usepackage[margin=26mm,top=24mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor,hyperref}
\definecolor{ink}{RGB}{19,60,78}
\definecolor{nav}{RGB}{12,96,109}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=nav,urlcolor=nav,
pdftitle={\notetitle},
pdfauthor={Jiarui Zhang},pdfsubject={Normal residual towers and integral homology}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}

\newcommand{\Tor}{\operatorname{Tor}}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\tr}{\operatorname{tr}}

\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{1.2em}{2.6em}}
\makeatother
\hypersetup{bookmarksdepth=2}

\newcommand{\startnote}[2]{
  \thispagestyle{plain}
  \begin{center}
  {\small\color{nav}\sffamily PREPRINT\qquad JANUARY 2027}\\[11pt]
  {\fontsize{20}{25}\selectfont\color{ink}\bfseries #1\par}
  \vspace{8pt}
  {\large #2}
  \end{center}
}
\newcommand{\Mah}{\mathfrak m}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\HS}{\mathrm{HS}}

\newcommand{\eps}{\varepsilon}

\newcommand{\calM}{\mathcal M}

\newcommand{\diagunit}{\boldsymbol{\mu}}

\newcommand{\ex}{\mathbb E}

\begin{document}
\startnote{Vanishing first-homology torsion growth\\[3pt] in a normal tower of a closed three-manifold}{\href{https://orcid.org/0009-0007-3220-6520}{Jiarui Zhang}}
\begin{abstract}
We propose a construction on the double of a compact mapping torus whose interior is a four-punctured sphere bundle.
The proposed tower corresponds to nested subgroups normal in the full fundamental group of the closed orientable aspherical double, of strictly increasing $2$-power indices and with trivial intersection. Its normalized logarithmic first-homology torsion would tend to zero although the double has positive hyperbolic volume sum. The main step is a small-torsion refinement retaining a prescribed finite $2$-group quotient. A restriction on possible coincidences of spectral parameters separates two length scales in the row equations. Integral content is bounded on two whole matrices, so exceptional families need no separate integral structures.
\end{abstract}

\input{target}

\input{matrix}

\input{collision}

\input{test}

\input{propagation}

\input{cost}

\section*{Scope and related work}
The argument concerns the zero limit. It makes no claim about oscillation along the same tower or about closed hyperbolic base manifolds. The proof uses a polynomial specialization after rescaling the rows and columns to control root multiplicities. The integral bounds apply to whole matrices.

Kammeyer \cite[Theorem 8 and discussion of (9)]{kam} gives a counterexample for finite CW complexes and explicitly distinguishes the closed aspherical problem. He and Jian \cite{hj} treat a seven-dimensional manifold case without asphericity. Thus the proposed contribution concerns the aspherical, closed three-dimensional setting of \cite[Conjecture 3.26]{luck}. We do not count the general CW-complex case of \cite[Conjecture 1.2]{hl} as a new target.

Nth Research Collective and D'Ambrosio \cite[Theorem~1.2 and p.~3]{da} obtain zero growth in every degree along a cofinal normal chain on a compact special cube complex with nonzero $L^2$-torsion. The complex is aspherical but is not a manifold. Shiwei Chen \cite[p.~3]{chen2} explicitly separates the closed aspherical problem from his examples for groups of type F and closed nonaspherical manifolds.

In dimension three, Guo \cite[Remark~4.2]{guo} obtains vanishing torsion on a cusped tower with regular bonding maps, without asserting regularity over the initial base. Sihan Chen \cite[Theorem~1.1]{chen} obtains positive growth in fully invariant towers of closed hyperbolic three-manifolds. Requirebuzz \cite[Theorems~1 and~2, p.~1]{req} uses proper quotients of the manifold group in dimension three. Here trivial intersection is required in the full fundamental group of the fixed closed base.

\paragraph{Disclosure.} OpenAI Codex generated most of the mathematical argument and text and assisted with literature searches, computational checks and a local Lean proof concerning the multiplicities of minors after cutting. The accompanying \texttt{Cut.lean} proves \texttt{TowerCut.cut\_order} under offset and segment hypotheses, including the required nonvanishing of selected open minors. It does not verify the tower construction or the main theorem. No external peer review or independent human verification is claimed.

\end{document}

%% file: target.tex
\section{The target and the reduction}
For a connected finite cover put
\[
 \tau(Y'/Y)= [Y':Y]^{-1}\log|\Tor H_1(Y';\Z)|.
\]
For a group, residual will mean that the subgroups have trivial intersection. In this paper normality is always with respect to the original group.
\begin{main}\label{main}
Take the compact mapping torus $X$ of $T_{12}T_{23}^{-1}$ on a disk with three holes, using the standard curves around consecutive pairs.
More precisely, label the inner boundary circles $1,2,3$ in order along a line, and take the boundaries of small regular neighborhoods of each consecutive pair joined by the intervening straight arc. Choose the usual ordered meridians from the outer boundary and the twist sign as in the presentation below. Let $\calM=DX$ be its double along the full boundary. There is a nested normal residual tower of connected covers of $\calM$ of strictly increasing $2$-power degrees with $\tau(\calM_j/\calM)\to0$.
\end{main}
After replacing the four boundary circles by punctures, the curves meet minimally twice and cut the sphere into four once-punctured disks. Indeed the two partitions cross, so the curves cannot be disjoint, and the standard representatives may be chosen with two crossings. They fill, and each twist occurs once, with opposite signs. Thus Penner's construction for orientable surfaces \cite[Section~2]{penner} gives pseudo-Anosov monodromy. The two-shear trace calculation in \cite[Theorem~2.5 and the ensuing computation]{twists} gives $2+2^2=6$.
The punctured fiber is connected and orientable with Euler characteristic $-2$, and the monodromy preserves orientation and fixes all four punctures. Hyperbolization for punctured surface bundles \cite[Section~1.1]{bundles} gives a complete finite-volume hyperbolic interior with four cusps. Write $V$ for its volume.

The double is closed and orientable. Incompressibility of the cusp tori gives injective edge maps, so the universal cover is a tree of contractible spaces glued along contractible lifts of tori. In particular the double is aspherical with infinite fundamental group, hence irreducible and prime in dimension three \cite[Section~5.2]{luck}. The four gluing tori give its JSJ decomposition since the two complementary pieces are hyperbolic \cite[Proposition~1.9]{jsj}.

By \cite[Theorem~4.2]{luck}, the universal cover is determinant-$L^2$-acyclic and its $L^2$-torsion is $-2V/(6\pi)$. This also equals its analytic $L^2$-torsion by the discussion following \cite[Conjecture~3.26]{luck}. That conjecture for $d=3$ and $n=1$ predicts $+2V/(6\pi)$ along every descending chain of finite-index subgroups normal in the original group with trivial intersection. One starts with the full group. No cofinality among all finite quotients is required.

Consequently Theorem~\ref{main} would contradict this prediction and \cite[Conjecture~1.1]{hl}. In each connected closed orientable cover the only possible homological torsion is in degree one, since $H_2\simeq H^1$ is free. Thus normalized alternating integral torsion is $-\tau$ and would tend to zero instead of $-2V/(6\pi)$. This gives the contradiction to the closed aspherical specialization of \cite[Conjecture~1.2]{hl}, with $m=1$ and the same chain conventions as in Conjecture~1.1 there. See also the explicit formulations in \cite[Definition~8.7 and Conjectures~8.9 and~11.1(5)]{original}. The double contains incompressible tori. This argument leaves the closed hyperbolic and arithmetic congruence cases open.

\subsection{The core group}
With free generators $x,a,z$ about the holes put $r=xaz$. The first twist conjugates $x,a$ by $xa=rz^{-1}$ and fixes $z$. The second, inverse, twist conjugates $a,z$ by $(x^{-1}r)^{-1}$ and fixes $x$. These formulas follow by letting the paths to the enclosed holes cross the annulus of the twist. Both twists fix $r$. Use the convention $t^{-1}gt=T_{12}T_{23}^{-1}(g)$. The image of $z$ is $r^{-1}(t^{-1}xt)z(t^{-1}x^{-1}t)r$. The relations in the basis $x,z,r$ are therefore
\[
 [r,t]=1,\qquad [x,trz^{-1}]=1,\qquad [z,r^{-1}xt]=1.
\]
Putting $y=zr^{-1}t^{-1}$ and eliminating $z$ gives
\begin{equation}\label{presentation}
 G=\pi_1X=\langle x,y,r,t\mid xy=yx,\ rt=tr,\ rytx=xtyr\rangle .
\end{equation}

The free-by-cyclic group $G$ is residually a finite $2$-group. To recall the argument, intersect all normal subgroups of the free group of $2$-power index up to a given bound. These characteristic quotients separate the free group, by residual $2$-finiteness of free groups. On each such quotient the induced monodromy acts trivially on the Frattini quotient, since it acts trivially on the free abelianization. In its group algebra over $\F_2$ this means the automorphism acts trivially on the augmentation ideal modulo its square, hence on all successive quotients by powers of the ideal. The ideal is nilpotent, by induction using a central involution. The automorphism is unipotent and has $2$-power order. Now use a sufficiently large cyclic $2$-power quotient for time. This also separates words of nonzero time exponent.
For completeness, to separate a nonempty reduced syllable word in a free group, map each generator to $1+Z_i$ in the noncommuting power series algebra over $\F_2$. From a syllable of exponent $e\ne0$ the first positive degree is $2^{v_2(e)}$ with coefficient one, also for negative $e$ by formal inversion. Choosing these degrees in every syllable gives a monomial that cannot arise by skipping a syllable, since skipping would decrease the number of runs of letters. Truncate above its total degree. The group of units with constant coefficient one in this finite algebra has order a power of two.

\begin{prop}[Core refinement]\label{prop}
Fix a finite $2$-group quotient of $G$. For every $\eps>0$ there is a finite $2$-group quotient factoring onto it, of arbitrarily large order, such that the associated cover has $\tau(X'/X)<\eps$.
\end{prop}
Assuming Proposition~\ref{prop}, enumerate all finite $2$-group quotients of $G$. Before step $j$ take the joint image of the previous quotient and the next on the list. Apply the proposition with error $1/j$ and increase the order strictly. The resulting normal chain $D_j$ in $G$ is residual and gives covers $X_j$.

\subsection{How a residual chain passes to the double}\label{doubling}
Fix paths to the boundary components and corresponding peripheral groups $P_i$. Choose a nonidentity $v_i\in P_i$ for each. Use the fundamental groupoid with one vertex for each copy of $X$, identical markings of the two vertex groups, and arrows $e_i$ from the positive vertex to the negative one. With paths read in order the relations are $e_i g^- e_i^{-1}=g^+$ for $g\in P_i$. Send both vertex groups identically to $G$ and $e_i$ to $v_i^a$. This respects the relations by abelianness of $P_i$ and gives an epimorphism $f_a:\pi_1 \calM\to G$ at the positive vertex.

Each fixed nonidentity word survives under $f_a$ for all sufficiently large integers $a$. A reduced word crossing $k>0$ edges gives
$g_0 v_{i_1}^{\pm a}g_1\cdots v_{i_k}^{\pm a}g_k$.
Use the faithful hyperbolic holonomy and choose unipotent lifts $I+N_i$ of the $v_i$ in $\mathrm{SL}_2(\C)$. The degree-$k$ coefficient in the matrix polynomial is
$\pm g_0N_{i_1}g_1\cdots N_{i_k}g_k$
with arbitrary fixed lifts of the $g_j$. For each $N_i$ its image and kernel are the same cusp line.
Adjacent lines do not match under the intervening $g_j$. Distinct cusps have distinct orbits of parabolic fixed points and the stabilizer of the chosen point is precisely the peripheral group. At identical cusps a match would contradict reduction. Thus the leading coefficient is nonzero. The polynomial is $\pm I$ only finitely often. A nontrivial word with no crossings already survives.
Indeed the lifts of disjoint embedded cusp neighborhoods are disjoint horoballs. Two with the same ideal center intersect and hence coincide. The stabilizer of a lift is exactly the image of the fundamental group of that cusp. Writing $N_i=u_i\phi_i$ in rank-one form, the intervening factors in the leading coefficient are the nonzero scalars $\phi_{i_j}g_j u_{i_{j+1}}$.

Let $m_j$ be the least common multiple of the orders of the $v_i$ modulo $D_j$. Start at the trivial quotient. After defining $a_j$ through a level $j$, choose $a\equiv a_j\pmod{m_j}$ large enough to separate the next nontrivial word of an enumeration. Pick a deeper level $j'$ detecting its image and use $a$ on levels $j+1,\ldots,j'$. Thus the kernels $f_{a_j}^{-1}D_j$ are nested, normal and residual, with exactly the original indices.
Here $D_0=G$, $a_0=0$, $j'>j$ and $m_j\mid m_{j+1}$. At each change the two homomorphisms agree modulo the older kernel. This preserves all earlier detections.
\par
At level $j$ label the sheets by $Q_j=G/D_j$ and let $\overline P_i$ be the image of $P_i$. On both vertex spaces the right action factors through the regular $Q_j$-action in the groupoid markings. The boundary matching $h\mapsto h\overline v_i^{a_j}$ preserves $h\overline P_i$ and commutes with its peripheral action. Only a levelwise, unmarked identification is needed.
Both vertex groups are transitive on the sheets. Each lifted boundary component is labelled by a coset of the peripheral image. Gluing by $v_i^{a_j}$ preserves each such coset and acts by a translation on its torus cover. These translations are isotopic to the identity, and extending the isotopies over disjoint collars identifies the unmarked cover with $DX_j$. Folding, excision and the long exact sequence of the pair give
\[
 H_1(DX_j;\Z)\simeq H_1(X_j;\Z)\oplus H_1(X_j,\partial X_j;\Z).
\]
By Poincar\'e--Lefschetz duality and universal coefficients the two summands have torsion groups of equal order. Consequently $\tau(\calM_j/\calM)=2\tau(X_j/X)$, proving Theorem~\ref{main} subject to the proposition. The closed chain is not asserted to be cofinal among finite quotients. In fact a nontrivial map to $C_2$ supported on a cycle of the underlying graph kills both vertex groups and cannot factor through these quotients.

%% file: matrix.tex
\section{The integral order and specialization}\label{matrix}
Use $n$ sheets of a finite quotient of $G$ with its regular action, allowing identical repetitions. On functions put $R_g f(h)=f(hg)$, and write $X_0,Y,R,T$ for the four generators. Twist $x,y$ by $s,w$ respectively. Write $\Mah$ for logarithmic Mahler measure and $\Delta(J)$ for a gcd of the largest generically nonzero minors of a Laurent matrix $J$, retaining integer content over $\Z$. Empty minors are one.
\begin{lemma}\label{box}
Refine the quotient by the coordinate homomorphisms for $x,y$ modulo $l$, taking the joint image. For the corresponding connected cover $X(l)$ we have
\[
 \limsup_{l\to\infty}\tau(X(l)/X)\le \frac{\Mah(\Delta(M))}{n},
 \qquad M=
 \begin{pmatrix}
 I-T&-(I-R)\\ I-swX_0TY&wRY-sX_0
 \end{pmatrix}.
\]
\end{lemma}
\begin{proof}
Apply the crossed homomorphism rule $c(gh)=c(g)+R_gc(h)$ with twists to \eqref{presentation}. In column order $x,y,r,t$ this gives
\[
 J=\begin{pmatrix}
 I-wY&sX_0-I&0&0\\
 0&0&I-T&-(I-R)\\
 wRYT-I&R-sX_0T&I-swX_0TY&wRY-sX_0
 \end{pmatrix}.
\]
Replace $s,w$ by cyclic shifts. This is the first coboundary on the resulting cover of the presentation complex. Its integral cokernel and the first homology have the same torsion elementary divisors by transposition and freeness of the image of the first boundary. First homology depends only on the fundamental group.

The action on the $nl^2$ sheets is a repetition of the regular action of the joint image. Dividing the log torsion by $nl^2$ therefore gives precisely $\tau(X(l)/X)$, even if the two quotients overlap. Apply \cite[Theorem 3]{le} to the cokernel of $J$ over $\Z[s^{\pm1},w^{\pm1}]$. Its torsion submodule has order $\Delta(J)$, as localization at each height-one prime and Smith form there show. Tensoring the presentation with the integral group ring of $(\Z/l)^2$ gives the indicated cokernel by right exactness. The shortest nonzero vector of $l\Z^2$ tends to infinity, so the general upper limit gives the stated inequality with $\Delta(J)$.
In detail, let $Q'$ be the joint image. There are $nl^2/|Q'|$ regular orbits, and each contributes the same log torsion. For this fixed original action, the denominator in the module theorem is $l^2$, so passage to the normalized connected quantity introduces the further factor $1/n$. We use only an upper bound along the square sublattices, including their dyadic subsequence.

Invert $\det(I-sX_0)$, a product of cyclotomic factors up to sign. The principal cocycles with blocks $I-sX_0,I-wY,I-R,I-T$ split off the first column block as zero. The first row now eliminates the $y$ column block, leaving $M$. At every height-one prime away from the inverted factors the torsion orders agree. Thus $\Mah(\Delta(J))=\Mah(\Delta(M))$. The finite specializations above always use $J$, since an inverted factor can vanish there.
\end{proof}

\section{Periodic arrays retaining the old quotient}\label{arrays}
Fix the old quotient $P$, of order $q$, as in Proposition~\ref{prop}. Write $x_P,y_P,r_P,t_P$ for its distinguished elements. Use even periods $m,N$ for horizontal positions $j$ and vertical positions $i$ respectively, with $\ord(x_P)\mid m$ and $\ord(y_P)\mid N$. All periods and all orders of roots of unity used in the construction will be powers of two.

On \(P\) times the position space write the
actual group coordinate at position \((i,j)\) as
\(z\,y_P^i x_P^j\), \(z\in P\). Thus \(x,y\)
increment \(j,i\) without changing \(z\), and \(r,t\)
act on \(z\) by right multiplication by
\[
     (y_P^i x_P^j)r_P(y_P^i x_P^j)^{-1},\qquad
     (y_P^i x_P^j)t_P(y_P^i x_P^j)^{-1}.
\]
Write their regular matrices on \(q\) coordinates
as \(\widehat R_{ij},\widehat T_{ij}\).
They commute at each site. With these conventions
the relations on any such matrices \(R,T\) are
\begin{equation}\label{eq:flat}
 [R_{ij},T_{ij}]=1,\qquad
        R_{ij}^{-1}T_{i,j+1}=T_{i+1,j} R_{i+1,j+1}^{-1}.
\end{equation}
Indeed these are the two paths in the last relation
of \eqref{presentation} together with the remaining commutator.
We multiply the old pair by two scalar arrays satisfying
the same relations.

Fix an even horizontal period \(b\ge2\) divisible
by the order of \(x_P\). Choose an even \(D\)
divisible by the exponent of \(P\), with strictly
larger 2-part. Take \(b,D\) to be powers of two. All data so far are called old
data. We will take \(m\) an arbitrarily large multiple
of \(b\) and require \(m/b\) divisible by the order
of the finite group generated by the old matrices
and the \(D\)-th roots of unity. Next take
\(L=D\,2^a\) arbitrarily large at that fixed \(m\),
and finally \(N\) an arbitrarily large even multiple
of the order of \(y_P\). The group used for the divisibility condition on $m/b$ is contained in the product of a scalar cyclic $2$-group and the old regular $2$-group. All the divisibilities are therefore achievable. Write \(\diagunit_d\)
for the group of \(d\)-th roots of unity.

Use independent uniform choices
\(g_{ij}\in\diagunit_D\), indexed by \(i\bmod N\)
and \(j\bmod b\), and put
\begin{equation}\label{eq:g}
 R^0_{ij}=\widehat R_{ij}\frac{g_{i,j+1}}{g_{i+1,j}},
 \qquad
 T^0_{ij}=\widehat T_{ij}\frac{g_{i,j}}{g_{i+1,j+1}} .
\end{equation}
The second scalar array, independent of the first,
uses independent uniform \(c_i,d_j\in\diagunit_L\)
of periods \(N,m\). Set
\begin{equation}\label{eq:phases}
            z_{ij}=c_i d_j^{(-1)^i},\qquad
            R_{ij}=z_{ij}R^0_{ij},\qquad
            T_{ij}=z_{ij}T^0_{ij}.
\end{equation}
Direct substitution shows \eqref{eq:flat} in both
steps. The exponent sign uses even \(N\). Each
horizontal list of \(R^0,T^0\), called a template,
has period \(b\) and belongs to a fixed finite set
independent of \(m,L,N\).

All these choices occur together by decomposing one
regular representation. To check this, take abelian
groups
\(A_1=C_D^{N b}\), \(A_2=C_L^N\times C_L^m\),
with their standard generators. The group \(C_N\times C_m\)
of positions acts on \(A_1\) by the indicated shifts
reduced modulo the periods. On \(A_2\) the horizontal
shift cycles the last \(m\) generators, the vertical
one cycles the first \(N\) and inverts all the last
\(m\). These actions commute and respect the periods.
Use the ambient finite group
\[
              P\times\big((A_1\times A_2)
                                  \rtimes (C_N\times C_m)\big).
\]
Map \(x,y\) in the second factor to the corresponding
shifts. For \(r,t\) take the ratios of the indicated
\(A_1\) generators at the origin in \eqref{eq:g},
and in each case multiply by the two zeroth generators
of \(A_2\). The relations hold by \eqref{eq:flat},
which is valid already on the formal abelian generators.
On the first factor use the old quotient.

In the regular right action, write a point of the
semidirect product as a base element followed by
its position. Multiplication by a base element adds
the translate indexed by this position. Thus Fourier
decomposition on \(A_1\times A_2\), after the change of
coordinates on \(P\), gives exactly the arrays above
with all characters and their full multiplicities.
Characters are not chosen to discard any subspace.
The restriction to the image of \(G\) is a repetition
of its regular representation. The computations below
use the whole ambient sheet count \(n=q m N |A_1||A_2|\)
for normalization. It cancels the same repetition
factor exactly. The actual quotient retains \(P\)
and the position groups.

In a conditional calculation we may leave the later
rows of \(g\) unexposed. This use of conditional
probabilities concerns a finite average over every
character in the regular representation, not a choice
of a nonnormal covering.

\section{The layer matrices}\label{sec:rows}
Consider $M$ from Lemma~\ref{box} in a fixed Fourier block.
Use unknowns $a_i=c_r$ and $b_i=c_t$ within row $i$, as columns over
the horizontal sites. The equations are
\begin{align}
 (I-T_{ij})a_{ij}-(I-R_{ij})b_{ij}&=0,\label{eq:comm}\\
 U_i(a_i,b_i)+w R_i V_{i+1}(a_{i+1},b_{i+1})&=0,\label{eq:row}\\
 U_i(a,b)_j&=a_j-s b_{j+1},\nonumber\\
 V_i(a,b)_j&=b_j-s T_{ij}R_{i,j+1}^{-1}a_{j+1}.\nonumber
\end{align}
Here $R_i$ acts diagonally by site. Indeed the third relation gives
$a+R Y b-X_0 b-X_0 T Y a$ before twisting, and \eqref{eq:flat}
gives the factorization in \eqref{eq:row}. The restriction of $U_i,V_i$
to the solution space of \eqref{eq:comm} will be denoted by the same
symbols. Over $\C$ this restriction, after splitting off the rank of the
constant commutator matrix, is ordinary constant basis reduction
followed by elementary row operations. It preserves all polynomial
divisors up to nonzero constants. For integral leading-coefficient
estimates we keep the original \eqref{eq:comm}.

Within one row put $z_j=c_i d_j^{\epsilon}$, $\epsilon=(-1)^i$,
$R_j=z_j R_j^0,\ T_j=z_j T_j^0$. A site is exceptional when $I-R_j$
or $I-T_j$ is singular. At fixed $m$ discard horizontal tuples $d=(d_j)$ for which
$d_j/d_k\in\mu_D$ for some $j\ne k$. Their fraction is at most
$\binom{m}{2}D/L$. Since $\mu_D$ contains all template eigenvalue ratios, every remaining row
for every $c_i$ has at most one exceptional site. A row with none
will be called ordinary.

For an ordinary row parametrize \eqref{eq:comm} by
$a_j=(I-R_j)v_j,\ b_j=(I-T_j)v_j$.
Let $S$ be the shift $(Sf)_j=f_{j+1}$ and put
$B_j=I-R_j,\ D_j=I-T_j$. Then
\[
 U=B-s S D,\qquad
 T^{-1}V=D'-s S B',\qquad
 B'_j=R_j^{-1}-I,\quad D'_j=T_j^{-1}-I.
\]
The second identity uses that the old matrices at a site commute.
Thus a test of either row is of the same form, allowing a fixed sign
change, interchanging the old generators, taking inverses and replacing
$z_j$ by $z_j^{-1}$. For $U$, at $s\ne0$ the recurrence in $D_jv_j$
shows that a failure of surjectivity is exactly
\begin{equation}\label{eq:monodromy}
 s^m\in\Spec\big(M_{m-1}(z_{m-1})\cdots M_0(z_0)\big),\qquad
 M_j(z)=(I-z R_j^0)(I-z T_j^0)^{-1}.
\end{equation}
In particular the left nullity is at most the dimension per site,
hence at most $q$. Both $U,V$ are onto over $\C(s)$ on ordinary rows.

\paragraph{A single exceptional site.}
At such a site $k$ take a simultaneous eigenbasis of the two old
matrices. For each mode except the joint identity of the new pair,
take $(a_k,b_k)=(B_k v_k,D_k v_k)$ in that mode. At the joint identity
take independent $a_k,b_k$, retaining only $a_k$ as a square minor
for the $U$ calculation. For the $V$ calculation retain only $b_k$.
Equivalently at $k$ we modify the scalar pair of coefficients to
$(1,0)$ at a joint zero in the corresponding test. After starting
just past $k$, elementary propagation around the other sites shows
that nonsurjectivity implies
\begin{equation}\label{eq:exceptional}
 \det(P_{\rm rest}B_k-s^m D_k)=0
\end{equation}
in the indicated modified coordinates, where $P_{\rm rest}$ is the
ordered product of the other $M_j$'s. In fact $B_kv_k=sD_{k+1}v_{k+1}$
and $sD_kv_k=M_{k-1}D_{k-1}v_{k-1}$.
For $V$, the change $(a,b)\mapsto(T^{-1}b,R^{-1}a)$ is invertible even at an exceptional site. It carries the commutator solution space to that for the swapped inverse pair $(T^{-1},R^{-1})$ and carries the test to $T^{-1}V$. Thus the same argument works there.

Choose $m/b$ divisible by the old group orders. The product in
\eqref{eq:monodromy} at all arguments zero is identity, and so is
the product at all arguments infinity since every limiting factor is
$R_j^0(T_j^0)^{-1}$ and the template is periodic. The same is true of
cyclic reorderings. As all the other arguments go to zero or all to
infinity in \eqref{eq:exceptional}, $P_{\rm rest}$ therefore tends
to identity or to the inverse of the missing limiting factor. In
either case \eqref{eq:exceptional} has a nonzero polynomial as limit,
by simultaneous diagonalization. Thus after excluding a fraction
$o_{m,\rm old}(1)$ of the $d$ tuples as $L\to\infty$, every $U,V$
is onto over $\C(s)$ for \emph{every} $c_i$. Indeed an exceptional
$c_i$ is specified by $k,d_k$ and a fixed old root. With $d_k$ fixed
the other arguments are free. Clearing denominators, the vanishing
of all coefficients would be a proper polynomial condition. There
are only finitely many tests at fixed $m$ and old data. The usual
univariate root count and induction bound the fraction on the grid
by $O_{m,\rm old}(1/L)$. All exclusions can include the finite
Galois conjugates of their fixed defining equations.

%% file: collision.tex
\section{Coincidences at a source root}\label{collision}
Use $\mu_L$ for the $L$-th roots of unity. At each fixed old stage the number of possible horizontal templates of length $b$ is finite, independently of $m,L,N$. For a site of row $i$ write $z_j=c_i d_j^{\epsilon_i}$, $\epsilon_i=(-1)^i$.

\begin{lemma}\label{coll}
For sufficiently large allowed $m$, discard a fraction $O_{m,\rm old}(L^{-1})$ of source data $(d,c_i)$ on each row, in addition to the horizontal exclusions. Consider any remaining ordinary source and any $s\ne0$ with $s^m\ne1$ at which its $U$ is not onto. If either test $U$ or $V$ is not onto at this $s$ on a different row $h$, then
\[
                    c_h/c_i^{\epsilon_i\epsilon_h}\in\mu_D .
\]
The same list of at most $D$ choices works for all such roots and all target templates. The excluded source list uses no future random variables.
\end{lemma}

\begin{proof}
In the $U$ test of the target put $\rho=1$, in the inverse, swapped $V$ test put $\rho=-1$. Its arguments are then
\[
 z'_j=a z_j^\tau,\qquad
 \tau=\rho\epsilon_h\epsilon_i,\qquad a=c_h^\rho c_i^{-\tau}.
\]
The assertion is $a\in\mu_D$. On ordinary sites the factors $M_j$ of \eqref{eq:monodromy} are regular at zero and infinity, with all possible finite poles in $\mu_D$. Write $\chi(z,\Lambda)$ for the characteristic polynomial of the source product, with variable $\Lambda=s^m$. All arguments $z_j$ are first treated as independent indeterminates.

\paragraph{Removing fixed eigenvalues.}
For each source template take the minimum multiplicity $k$ of the generic root $1$ over products of any positive number of its complete periods with independent variables. The minimum exists in the nonnegative integers and is achieved at some $H$. Take $m/b\ge H+2$ for every template. Extra periods set to zero have product $I$. Even after fixing any one or two sites at zero, we can retain $H$ untouched periods and set all remaining sites to zero, recovering that minimum. Indeed the monic factor $(\Lambda-1)^k$ persists under every such regular specialization. Hence
\[
                     F(z,\Lambda)=\chi(z,\Lambda)/(\Lambda-1)^k
\]
has no constant root, also after putting any one or two variables equal to zero. A constant root would have to equal one by evaluation at the origin. If $F$ has degree zero, the template contributes nothing to the lemma.

\paragraph{Constant ratios.}
Let $G_1(z',\Lambda)$ denote the target characteristic polynomial. If for a fixed ratio $a\ne0$ the polynomials $F$ and $G_1(a z^\tau,\Lambda)$ share a monic factor of positive degree over $\C(z)$, then $a\in\mu_D$. In fact, in each variable $z_j$ separately, coefficients of a monic factor can have poles only where coefficients of the original monic polynomial do. This follows from integral closedness of the local discrete valuation ring. For the two polynomials the only possible poles are at $z_j\in\mu_D$ and at $a z_j^\tau\in\mu_D$, respectively. Neither has poles at zero or infinity. If $a\notin\mu_D$ these sets are disjoint, so every coefficient is constant in $z_j$. Doing this for every $j$ contradicts the absence of constant roots.

\paragraph{Monomial relations.}
For ordinary targets clear denominators in the resultant of these two polynomials in $\Lambda$. The resulting Laurent polynomial $A(z,a)$ over $\Q(\mu_D)$ is nonzero: at $a=0$ the unscaled target has just root one. Use denominators only from the factors of \eqref{eq:monodromy}, so they are nonzero on the ordinary locus.

At a grid zero, group the terms of $A$ after substitution by the exponent of a primitive $L$-th root modulo $L/D$. The extension degree is $L/D$, so each group sums to zero separately. After collecting like monomials, two distinct monomials must therefore have ratio in $\mu_D$. This gives finitely many possible relations
\[
            a^v=\omega z^u,\qquad \omega\in\mu_D,\quad
            u\in\Z^m,\quad v\ge0,\quad (u,v)\ne(0,0),
\]
at fixed $m$ and old data. A relation with $v=0$ discards $O_{m,\rm old}(L^{m-1})$ source tuples by the univariate root bound and induction. Otherwise put $z_j=t_j^v$ with $t_j\in\mu_{vL}$ and $a=\xi t^u$ with $\xi^v=\omega$. Ignore substitutions having no ordinary target points. For $u=0$, the preceding constant-ratio argument applies.

If $u\ne0$, the pulled-back resultant cannot vanish identically. If some $u_j$ differs from both $0$ and $-v\tau$, send just that $t_j$ to zero. Every target argument tends to zero or infinity. If all nonzero exponents equal $-v\tau$ and there are at least two, send two corresponding variables to zero at the same rate. The same conclusion holds. If there is just one, that target argument is fixed at a regular value and all others tend to one of the two extremes. In each case the target limit is a monic constant-coefficient polynomial. The limiting monic source has no constant root. This contradicts an identically vanishing resultant by continuity at these regular limits.

Thus for every nontrivial remaining relation outside the allowed constant ratios we may discard the image of the zeros of a nonzero Laurent polynomial on $\mu_{vL}^m$. This costs $O_{m,\rm old}(L^{m-1})$ tuples because $v$ is fixed before $L$.
In this counting argument the limits are taken on the rational resultant before clearing denominators. On every substitution with an ordinary point the pulled-back denominator is not identically zero. Each grid point satisfying the relation lifts by choosing any $v$-th roots $t_j$ of its $z_j$ and setting $\xi=a/t^u$. There are only finitely many possible $\xi$. The auxiliary grid $\mu_{vL}^m$ need not have power-of-two order and is never used to define a cover.

\paragraph{One exceptional target site.}
If site $j$ is exceptional then $a=\omega z_j^{-\tau}$ with $\omega\in\mu_D$. Take the resultant of $F$ with the modified determinant in \eqref{eq:exceptional}, with this substitution. Send $z_j$ to zero. All other target arguments tend together to zero or together to infinity, so by Section~\ref{sec:rows} the target limit is a nonzero polynomial with constant coefficients. Even a drop in its degree is harmless: the resultant is its product over the roots of the monic source. Thus this resultant is nonzero as a rational function. Discard the zeros of its numerator, at the same cost as above.

There are finitely many templates and choices at fixed $m$. For fixed $c_i$, the map $d\mapsto z$ is a bijection of the full grid. The union bound gives the stated fraction.
\end{proof}

\begin{remark}[Sharpness and the source exclusions]
Take $P=1$, $b=2$, $D\ge 4$ a power of two and $m$ a power of two divisible by $2D$. At an even source choose $g_i=(1,1)$ and $g_{i+1}=(1,-1)$. Then $R^0_j=(-1)^j$ and $T^0_j=-R^0_j$. Put $\zeta=\exp(2\pi\mathrm i/L)$ and $z_j=\zeta^{n_j}$ with $0<n_0<\cdots<n_{m-1}<L/D$. The source eigenvalue is
\[
    \Lambda=\prod_{a=0}^{m/2-1}
    \frac{\tan(\pi n_{2a}/L)}{\tan(\pi n_{2a+1}/L)}\in(0,1).
\]
At fixed $m$ such sources occupy a positive limiting fraction of the grid, so some survive the exclusions. At a separate even row $h$, any $\alpha\in\mu_D$ can give a collision by taking $c_h=\alpha c_i$, $g_h=g_i$, $g_{h+1}=\alpha g_{i+1}$. This reproduces the entire source. Thus $D$ is sharp for the union over templates.

Conversely the horizontal ratio test alone cannot suffice, even as $m$ grows. Take $L>D(m+1)$, $c_i=1$, and permute $1,\ldots,m$ so the even positions contain the outer quarters and the odd positions the middle half. All horizontal ratios pass. Still $0<\Lambda<1$ by the same formula, since $\log\tan(\pi x/L)$ is strictly concave for $0<x<L/4$ and the outer symmetric pairs have smaller sums than the inner pairs. At a separate odd row with the same template, $c_h=\zeta^{m+1}$ reflects each exponent to $m+1-n_j$ and merely permutes the exponents within each parity. It gives the same $\Lambda$ with $c_h\notin\mu_D$. Such source data must be excluded.
\end{remark}

%% file: test.tex
\section{A uniform two-row test for arbitrary old matrices}
\label{sec:test}
A row covector entering a row, after including the
previous \(R\), must annihilate the image under \(V\)
of the kernel of \(U\). If \(U\) is onto, its possible
continuation is unique up to the prescribed nonzero
transition scalar. If \(V\) is also onto, the
continuation on its domain is injective. We will
need many choices producing a loss of at least one
dimension on an arbitrary nonzero entering space.

The assertion below is needed at generic \(s\) and
at off-circle roots of eligible source rows. We
will exclude some additional source phases, with
a bound independent of the number \(N\) of rows.
We first work with \(d=(d_j)\) and \(s\) as variables.
All matrices on the horizontal sites have site
multiplicity \(q\), and all positions on a row are
read cyclically.

\subsection{Available choices on two new rows}
Suppose the first row has even index \(i\), and
the row of scalar choices \(g_{i,j}\) is known.
The rows of choices \(g_{i+1,j}\) and \(g_{i+2,j}\)
are fresh. Prescribe the former so that in the
first row \(R_j^0\) and \(T_j^0\) have disjoint
spectra at every site. Indeed the scalar multiplier
of \(T_j^0(R_j^0)^{-1}\) relative to the old pair is
\[
   \frac{g_{i,j}}{g_{i,j+1}}
                \frac{g_{i+1,j}}{g_{i+1,j+1}} .
\]
It can be prescribed to alternate between a primitive
\(D\)-th root and its inverse. The product of the
requirements over the even period is one.
The old eigenvalue ratios have smaller 2-part.

For the second row, denoted by primes, fix a site
\(k\) and one vector \(e\) of a simultaneous eigenbasis
of \(\widehat R_{i+1,k},\widehat T_{i+1,k}\).
Use bases over $\Q(\mu_D)$, taking independent
columns of the joint spectral projections. These
projections are polynomials in the two finite order
matrices over this field. No normalization of the
columns is required. We may choose \(g_{i+2,j}\) so that the two template
matrices \(R'^0_k,T'^0_k\) have eigenvalue one on
\(e\). The two separate denominators in \eqref{eq:g}
use different sites modulo \(b\), so this is possible.
The remaining choices can be fixed arbitrarily in
\(\diagunit_D\). With \(c'=d_k\) the actual matrices
at that site still fix \(e\). The other sites are
ordinary by the ratio exclusion on \(d\).
Both prescriptions of the auxiliary rows have
probability \(D^{-b}\) each. Choices for different
\(k,e\) need not be simultaneous.

\subsection{A kernel column in the second row}
For these second-row choices put \(B'_j=I-R'_j\),
\(D'_j=I-T'_j\); primes in this section designate the
second row only. On sites \(j\ne k\) define
\(S'_j=(B'_j)^{-1}D'_j\). To solve \(U'(a,b)=0\)
on the commutator solution space, take
\(a_j=s b_{j+1}\), so \(b_j=s S'_j b_{j+1}\)
away from \(k\). In particular
\[
     a_k=s^m C b_k,\qquad
     C=S'_{k+1}S'_{k+2}\cdots S'_{k-1}
\]
with a full circuit omitting \(k\).
Let \(E=\ker B'_k\) and \(P_E\) be its spectral
projection, orthogonal in unitary coordinates.
The matrices at \(k\) commute, with
\(e\in E\cap\ker D'_k\). Solve
\begin{align}
          P_E C b_k&=e,\label{eq:cbk}\\
          (I-P_E)b_k&=
          s^m (B'_k|_{E^\perp})^{-1}
                          (I-P_E)D'_k C b_k .\nonumber
\end{align}
These equations imply \(B'_k b_k=D'_k a_k\).
They work even if \(\ker B'_k\) is larger than the
joint fixed space. As \(d_k\to0\) with all other
\(d_j\) generic and fixed, the arguments
\(z'_j=d_k/d_j\) at \(j\ne k\) tend to zero and
\(C\to I\). Therefore the system is invertible at
\(s=0\) for generic \(d\). It gives a rational solution
with
\[
      b_k=b_{k,e}^0(d)+O(s^m),\qquad
                     b_{k,e}^0(d)\longrightarrow e
                                      \quad(d_k\to0).
\]
All site vectors \(b_j\) follow by the displayed
recurrence. The exponent \(m\) is fixed in this
local calculation.

\subsection{The phase in the first row}
Write \(c=c_i\), \(R_j=cF_j,\ T_j=cG_j\), where
\(F_j=d_jR_j^0,\ G_j=d_jT_j^0\); use \(F,G\)
locally also for the block diagonal matrices.
Put
\[
  A=\diag(G_j F_{j+1}^{-1}),\qquad
  H=I-sS,\qquad L_s=H^{-1}(F-s S G).
\]
The ordinary first-row maps in their \(v\)-coordinates
are
\[
 U=H(I-cL_s),\quad V=I-s A S-c G H,
\]
since \(V=(I-cG)-sAS(I-cF)\) and \(A S F=G S\).
The order here matters since \(F\) need not commute
with \(S\). Consequently
\begin{align}
  VU^{-1}
      &=\big(I-s A S+c B_s(I-c L_s)^{-1}\big)H^{-1},\label{eq:resolvent}\\
  B_s&=(I-s A S)L_s-G H .\nonumber
\end{align}
Here $AS=GSF^{-1}$. Substituting $L_s=G+H^{-1}(F-G)$ gives the useful factorization
\[
 B_s=(I-s^2GSF^{-1}S)H^{-1}(F-G).
\]
For actual phases the first factor is invertible for every $|s|\ne1$, since $GSF^{-1}S$ is unitary. The last factor is invertible by the disjoint spectra.
The second-row test vector propagated
back across the first \(R\), omitting the nonzero
scalar \(c\), is
\[
       v_{k,e}=F V'(a,b),\qquad
       (v_{k,e})_j= F_j b_j-s^2 G_{j+1} b_{j+2}.
\]
This is \eqref{eq:flat}, which continues to hold with
\(c\) removed from the first pair. In particular
\(v_{k,e}\) does not depend on \(c\). We work with
\(m\ge3\).

\begin{lemma}[A square spanning minor]\label{lem:span}
For each \(k\), generically in \(d,s\), the \(mq\) columns
\[
      L_s^u H^{-1}v_{k,e}\qquad
      (0\le u<m,\ e\text{ in the selected basis at }k)
\]
are a basis. Each \(e\) may use its own second-row template.
\end{lemma}

\begin{proof}
Order the sites \(k+1,\ldots,k+m\), renaming \(k\) as \(m\).
Put the \(q\) columns \(b\) from the second-row solutions in
a matrix \(Y\), and the corresponding vectors \(e\) in an
invertible matrix \(E\). Then the test columns form
\((F-s^2SGS)Y\), even when the templates used for the
columns of \(Y\) are different. Work first over the rational
function field and put
\[
  P=\operatorname{diag}(s^{m-j} I_q)_{j=1}^m,\qquad
  Z=P^{-1}sSP,\qquad Y_*=P^{-1}YE^{-1}.
\]
The superdiagonal of \(Z\) consists of identity blocks and the
closing block is \(s^m I_q\). Write \(J=Z|_{s=0}\).
By the second-row recurrence and \eqref{eq:cbk},
\(Y_*\) is regular at \(s=0\) for generic \(d\), and
\[
       \lim_{d_m\to0}Y_*|_{s=0}=
       \mathcal I_m:=\operatorname{col}(I_q,\ldots,I_q).
\]
Indeed each column in block \(j\) before multiplying by \(E^{-1}\)
is \(S'_j\cdots S'_{m-1}b_m\), with its own second-row choices.

Define
\[
 K=P^{-1}L_sP=(I-Z)^{-1}(F-ZG),\qquad
 B_*=(I-Z)^{-1}(F-ZGZ)Y_*.
\]
The desired columns, after applying $P^{-1}$ on the left and $E^{-1}$ on each set of $q$ columns on the right, become
\[
                   [B_*,KB_*,\ldots,K^{m-1}B_*].
\]
Set $s=0$. Now $K$ is block upper triangular with last diagonal block $F_m$, and the last block of $B_*$ is $F_m(Y_*)_m$. Divide the last $q$ rows by $d_m$ and then let $d_m\to0$. These rows converge to $[R_m^0,0,\ldots,0]$.

Write $J_a$ for the open shift on the first $a$ sites and define
\[
 K_a=(I-J_a)^{-1}(F_{[a]}-J_aG_{[a]}),\qquad
 Q_a=[\mathcal I_a,K_a\mathcal I_a,\ldots,K_a^{a-1}\mathcal I_a].
\]
In the indicated limit $K\to K_{m-1}\oplus0$ and
$B_*\to\operatorname{col}(K_{m-1}\mathcal I_{m-1},0)$, since
$(I-J)\mathcal I_m$ is supported on the last site and $G_m\to0$.
Expanding the scaled determinant along its last block row gives
\[
                  \pm\det(R_m^0)\det(K_{m-1})^2\det(Q_{m-1}).
\]
The latter polynomial determinant $\det Q_{m-1}$ is nonzero by induction. Indeed $Q_1=I_q$ and at $d_a=0$ one gets
$\det Q_a=\pm\det(K_{a-1})\det Q_{a-1}$
with $\det K_{a-1}=\prod_{j<a}\det F_j$ nonzero generically. These specializations prove rational nonvanishing. Zero phases are never used in the finite groups.
\end{proof}

\subsection{Exceptional source data and the conditional test}
Fix all templates and all the choices just described,
as functions of the already exposed rows. At fixed
\(m\) there are only finitely many. By the preceding
lemma, outside a proper algebraic exceptional set of
\(d\)'s there is a finite set \(\mathcal E(d)\)
of \(s\)'s, of cardinality bounded in terms of \(m\)
and the old data alone, outside which all the spanning
tests, the kernel constructions and the invertibility
of \(B_s\) hold. Indeed retain one nonzero maximal
minor for each spanning assertion and clear its
denominators along with the denominators in the
construction. Exclude the \(d\)'s where the required
polynomials vanish identically in \(s\). We may
make the whole list Galois stable by taking all
conjugate polynomials over the fixed cyclotomic
coefficient field. These extra exclusions on \(d\)
have fraction \(O_{m,\rm old}(1/L)\).
The list is taken over every possible known row $g_i$ and every possible old position modulo the old periods. The first prescription is shared by all $k,e$ at that row. Only the second prescription can depend on $k,e$. Hence the exceptional set does not depend on a future realization or a union over $N$ rows.

We may exclude as source rows all those with a
nonzero root of \(\det U\) in \(\mathcal E(d)\)
for which \(s^m\ne1\). This condition is Galois
stable with the corresponding conjugate templates.
At any fixed such \(s\), the determinant of
\(I-c F-s S(I-c G)\) is a polynomial in \(c\)
of degree at most \(mq\), nonzero at zero because
\(I-sS\) is invertible. The resulting additional
fraction is \(O_{m,\rm old}(1/L)\), even after
taking the union for every possible source template
and either parity (using \(d_j^{-1}\) in place of
\(d_j\) for odd sources). No future row variable is
used to decide a source exclusion. In particular all
off-circle roots of any eligible source are outside
\(\mathcal E(d)\). A transcendental choice of \(s\)
is also outside this set for the actual cyclotomic
parameters.

\begin{lemma}[Two fresh rows]\label{lem:test}
Fix allowed \(d\), any nonzero \(s\) off the unit
circle outside \(\mathcal E(d)\), and a nonzero
entering covector at an even row \(i\).
Condition on the past, which may include \(g_i\),
but leave \(g_{i+1},g_{i+2},c_i,c_{i+1}\) fresh
and independent. There is a constant \(\kappa>0\)
depending only on the old data such that, for all
sufficiently large \(L\) at fixed \(m\), the probability
of excluding that covector or encountering a row
not onto in one of the tests \(U,V\) is at least
\(\kappa m/L\).
\end{lemma}
\begin{proof}
Prescribe \(g_{i+1}\) as above. For each \(k\),
\eqref{eq:resolvent} and the spanning lemma imply
that for some choice of \(e\) the test of the entering
covector on \(V U^{-1}v_{k,e}\) is a nonzero rational
function of \(c\). Otherwise the positive Taylor
coefficients would annihilate the spanning family
after the invertible factor \(B_s\).
Each such test, with its associated \(g_{i+2}\)
chosen, fails to exclude the given covector at only
\(O_{\rm old}(m)\) ordinary values of \(c\) after
excluding poles. This follows by clearing the first
row determinant of size \(mq\). Nonordinary first
phases also number \(O_{\rm old}(m)\).
If the second row is onto, the necessity of this
test is exactly the annihilation of its kernel after
the first continuation, up to nonzero scalar factors.

The \(m\) events \(c_{i+1}=d_k\) are disjoint. For
each of them the specified second choice \(g_{i+2}\)
has probability \(D^{-b}\), independently of the
first phase. Thus one can take
\(\kappa=D^{-2b}/2\). This proof allows the entering
covector to depend arbitrarily on earlier rows and
on the chosen \(s,d\).
\end{proof}

%% file: propagation.tex
\section{Propagation and local multiplicities}\label{sec:propagation}

Fix an allowed tuple \(d\). A left kernel vector
of the restricted system
\eqref{eq:row} obeys
\begin{equation}\label{eq:dual}
 \ell_i U_i + w\,\ell_{i-1} R_{i-1} V_i=0 .
\end{equation}
On an open interval of rows with all $U_i,V_i$ onto, every space
of possible incoming covectors propagates injectively on some
subspace, with no increase of dimension. Whether a nonzero covector
can continue does not depend on the nonzero $w$, which is removed by
scaling at successive rows.

\subsection{Removing dependence on the second variable}
At a fixed transcendental \(s\) off the unit circle
all row maps are onto. Start with the whole space of
dimension \(mq\) entering the first row, without
imposing a cyclic condition. Use pairs beginning
at \(0,2,\ldots,N-4\), stopping before the last
pair to avoid reusing \(g_0\). Initially reveal
only \(g_0\) and the horizontal phases. Each pair
uses two fresh rows of \(g\) and two fresh \(c\)'s.
The incoming space is measurable with respect to
the revealed variables, including the previous
\(R\), which can use \(g_i\) at row \(i-1\).
At each surviving step choose any nonzero row of
the incoming space. By Lemma~\ref{lem:test} the
conditional probability of a dimension decrease
is at least \(\kappa m/L\).

For clarity, the expected number of active trials
is at most \(mq L/(\kappa m)\): sum the conditional
decrease estimates over all trials and use the
initial dimension. Thus the probability of surviving
the entire string is at most this bound divided by
the number of trials. At fixed \(m,L\) it can be
made arbitrarily small by increasing \(N\).
The disappearance test is a rank condition over
a rational function field since all coefficients
before inserting \(s\) are algebraic. A transcendental
value detects it exactly. It is Galois stable and
persists under field extension.

When complete disappearance holds, the restricted system is onto for
every nonzero $w$ over an algebraic closure of $\C(s)$. Indeed no
nonzero cyclic solution of \eqref{eq:dual} can exist. The gcd of
the maximal minors in this block has no nonmonomial $w$ factor:
a factor of positive width in $w$ would have a nonzero root over
this field. Thus this block's gcd is a polynomial in $s$ up to
Laurent units. It remains to control its roots away from the
unit circle.

\subsection{One possible origin of a root}
For an ordinary source row \(i\) satisfying all
the source conditions above, fix \(d,c_i,g_i,g_{i+1}\)
and a nonzero root \(\lambda\) of \(\det U_i\)
with \(|\lambda|\ne1\). Put
\[
 K_0=\left\lfloor L/\sqrt m\right\rfloor,\qquad N>2K_0+4 .
\]
The probability that any of the next \(K_0\) rows
has \(U\) or \(V\) not onto at \(\lambda\) is at most
\(K_0 D/L\) by Lemma~\ref{coll}.
Indeed we can first fix all the templates for this
estimate, leaving every other \(c\) independent.
For the next estimate, do \emph{not} condition on
the future templates or on future nonsingularity.

Start at \(i\) with the covectors
\(\ell_i U_i(\lambda)=0\), a space of dimension at
most \(q\). Continue by \eqref{eq:dual}, stopping
also at any singular row. Use disjoint pairs
starting at even positions of the next \(K_0\) rows.
For an unpaired row reveal just its own \(c_j\) and
the next \(g_{j+1}\), so that no future data have
been exposed when a pair begins. This rule works
also across position zero by cyclic reading, because
the entire window uses distinct new rows.
While neither stopped nor reduced to zero, each pair
has conditional probability at least \(\kappa m/L\)
of decreasing dimension or stopping.
Counting a stop as removal of all remaining dimensions
gives at most \(qL/(\kappa m)\) active trials in
expectation.

Call this origin successful if all next \(K_0\) rows
are nonsingular in both tests and its dual space
disappears within that interval. There are at least
\(K_0/2-2\) complete pairs. The failure probability
conditioned only on the stated source data is at most
\begin{equation}\label{eq:fail}
 \varepsilon_m=
 \frac{K_0 D}{L}
 +\frac{Lq}{\kappa m(K_0/2-2)} .
\end{equation}
For fixed old data take \(m\) sufficiently large,
then \(L\) sufficiently large at that \(m\). This
bound is arbitrarily small. It applies to every
permitted source root, independently of \(N\).

\subsection{Charging the full algebraic multiplicity}
Fix a root $\lambda$ and a block surviving the generic test. Work at $s-\lambda$ over $\C(w)$. Use the restricted row system, with the constant commutator equations split off. Each row has $h=mq$ outputs and each variable site layer has at least $h$ columns. All the rows together are generically independent by setting $w=0$.

Cut the cyclic list into open segments by deleting at least one transition.
For layer $i$ let $d_i$ be its distance from the start of its segment, with the first distance zero. Thus $d_{i+1}=d_i+1$ inside a segment, and $d_{i+1}=0$ across a cut, with indices read cyclically. Over $\C(w)[s]$ multiply row block $i$ by $w^{d_i}$ and column block $i$ by $w^{-d_i}$, using all columns of that layer even if their number exceeds $h$. Each full-row minor is multiplied by a power of $w$, a unit for the $s-\lambda$ valuation. The diagonal blocks are unchanged. The coefficient of the transition from row $i$ to column block $i+1$ becomes
\[
  w^{1+d_i-d_{i+1}}
   =\begin{cases}
     1 & \text{inside a segment},\\
     w^{d_i+1} & \text{across a cut}.
   \end{cases}
\]
The resulting matrix has polynomial entries in $s,w$. Setting $w=0$ now gives the direct sum of the open segments with internal transition coefficient one.

Write $a$ for the minimum $s-\lambda$ valuation of the original full-row minors. Every transformed full-row minor is divisible by $(s-\lambda)^a$ already in $\C[w][s]$, since division by this monic polynomial has the same remainder before and after extending the coefficient ring to $\C(w)$. Divisibility persists at $w=0$. Each open segment with internal coefficient one has the same minor valuations as the open segment with variable coefficient $w$, by the same block scalings applied on the open interval. Its generic full row rank follows from row surjectivity at variable coefficient zero. Choose a minimizing full-row minor in each such segment. Their nonzero product is, up to sign, a full-row minor after specialization, so $a$ is at most the sum of the segment minima. This argument only specializes the polynomial matrix obtained after the scalings.

For this $\lambda$, make each successful source and the next $K_0$ layers one segment. Two such segments cannot overlap, since a successful source has no other singular row in its forward window. Make all remaining layers singletons. At $\lambda$ each successful open segment has full row rank. Its initial left kernel must disappear, and the subsequent surjectivities prevent a new left kernel from starting. The valuation is zero there. Singletons cost at most their own valuations. Restoring the split constant equations changes no polynomial divisors over $\C$ up to constants. Thus for a block $B$ with single layers $B_i$ taken at $w=0$ we have
\begin{equation}\label{charge}
 v_{s-\lambda}\Delta(B)
 \ \le\sum_{i\text{ failed or excluded at }\lambda}
                    v_{s-\lambda}\Delta(B_i).
\end{equation}
This argument does not replace multiplicity by nullity. The cut may depend on the root and does not change the covering.

%% file: cost.tex
\section{The full integral cost}\label{cost}
No integrality or Galois invariance for a selected subfamily of Fourier blocks will be assumed. There are two places where we use integral coefficients, on the complete matrix $M$ and on the complete specialization $M(s,0)$.

For a complex polynomial matrix $B$ of generic rank $r$, let $a(B)$ be the Hilbert--Schmidt norm of the coefficient of the least monomial in $\bigwedge^r B$. Compare exponents of $w$ first, then $s$. Normalize $\Delta(B)$ by its least coefficient to obtain $\delta_B$. Laurent monomials do not matter. Put
\[
             h(B)=\log a(B)+\Mah(\delta_B).
\]
Use $a=1,\ \delta=1$ in rank zero. The normalized measure is nonnegative by iterated Jensen. For a polynomial in $s$ alone it is the sum of $\log^+(1/|\lambda|)$ over nonzero roots counted with multiplicity. The reciprocal here is essential because the normalization is at the least coefficient.

\begin{lemma}\label{account}
The quantity $h$ is additive on orthogonal direct sums under constant unitary changes of basis. For integral $M$ one has
\[
                 \Mah(\Delta(M))\le h(M).
\]
For any block with $d$ site coordinates including multiplicity, $h(B)\le d\log 6$. The same holds for a single layer with the original commutator equations.
\end{lemma}
\begin{proof}
The highest nonzero exterior degree of a direct sum can only use the full individual ranks. Its exterior matrix is the tensor product on that summand and zero elsewhere. The least coefficient is therefore a tensor product. Every irreducible valuation of the gcd is the sum of the separate minimum valuations on these entries. Unitary changes preserve the norm and preserve the ideal generated by the minors. For an integral matrix the integral gcd divides every minor in the integral Laurent ring, so its least coefficient divides all entries at the least degree. Thus its absolute value is at most $a(M)$. Extension to $\C$ changes only the scalar normalization of the gcd, by factoring over an algebraic closure and descending the common factors.

Set $C=\bigwedge^r B$ and $W=C/\delta_B$, a Laurent polynomial matrix. Because the least coefficient of $\delta_B$ is one, the least coefficient matrix $A$ of $W$ has norm $a(B)$. The scalar polynomial $p=\tr(A^*W)/a(B)$ therefore has least coefficient $a(B)$. Applying Jensen first in $w$ and then in $s$ yields $\log a(B)\le\Mah(p)\le\int\log\|W\|_{\HS}$. Adding $\Mah(\delta_B)$ gives
\[
 h(B)\le\int\log\|\bigwedge^r B\|_{\HS}
       \le \frac r2\log\left(\frac{\int\|B\|_{\HS}^2}{r}\right)
        \quad (r>0).
\]
All integrals use normalized Haar measure on the variable torus. The top exterior power has rank one almost everywhere, so its norm is the product of the nonzero singular values. Use arithmetic-geometric mean and concavity. In each block with the original commutator rows, their squared norms sum to at most $8d$. The remaining rows have integrated squared norms summing to at most $4d$, since the monomials in each entry are orthogonal. For a single layer at $w=0$ the latter bound is $2d$. As $r\le2d$ the maximum of $(r/2)\log(12d/r)$ is $d\log6$ on this range. The result in rank zero is immediate.
\end{proof}
\begin{lemma}\label{alllayers}
For all layers in all blocks, including every repetition,
\[
                    \sum_{B,i}\Mah(\delta_{B_i})\le n\log 2 .
\]
\end{lemma}
\begin{proof}
The sum is $\Mah(\delta_{M(s,0)})$. Over the integral polynomial ring use the lower left identity block to eliminate $I-T$ on the left and $-sX_0$ on the right. Up to signs and the identity block the only remaining matrix is
\[
                    J_0=I-R-s(I-T)X_0 .
\]
This operation preserves the normalized gcd measure. We need no preservation of the coefficient norm under these nonunitary operations. Since $J_0$ is integral, $a(J_0)\ge1$. With $r$ its generic rank, the Hilbert--Schmidt norm of its top exterior power is almost everywhere the product of its $r$ nonzero singular values. For $r>0$ the arithmetic-geometric mean inequality and concavity give
\[
 \Mah(\delta_{J_0})\le h(J_0)\le
 \tfrac r2\log\left(\frac{\int\|J_0\|_{\HS}^2}{r}\right)
 \le \tfrac r2\log(4n/r)\le n\log2 .
\]
Indeed $R,T$ are permutations and the constant and linear terms are orthogonal after integration. The rank zero case is immediate.
\end{proof}

\subsection{Combining the estimates}
Discard whole blocks with bad $d$ or surviving generic propagation. Among remaining blocks mark as bad sources the nonordinary layers and the additional excluded sources in Sections~\ref{collision} and \ref{sec:test}. Denote the combined fraction of site coordinates discarded or marked by $\theta$. It can be made arbitrarily small: first choose allowed $m$ sufficiently large, then take $L$ sufficiently large, then $N$ sufficiently large. At fixed $m$ the horizontal and source exclusions cost $O_{m,\rm old}(1/L)$ in fraction by the finite-template bounds. Each layer individually has this bound, so averaging over layers costs no factor of $N$. Generic propagation has a vanishing exceptional fraction as $N\to\infty$ after fixing $m,L$.
For example, let $C_{m,\mathrm{old}}$ cover the finitely many horizontal and single-source exclusions, including nonordinary sites. Counting generic survival only for good horizontal data gives
\[
 \theta\le \frac{C_{m,\mathrm{old}}}{L}
       + \frac{qL}{\kappa(N/2-1)} .
\]
If $L/\sqrt m\ge10$, then $K_0/2-2\ge L/(4\sqrt m)$, so
$\varepsilon_m\le(D+4q/\kappa)/\sqrt m$.
All required lower bounds on $L$ at a fixed $m$ may be imposed together.

Apply Lemma~\ref{account} to the full matrix. Discarded blocks contribute at most their site count times $\log 6$. In a retained block the rank at $w=0$ remains the generic rank by row surjectivity after splitting the commutator. Thus its $\log a$ is exactly the sum of $\log a(B_i)$ over its layers. Its normalized gcd has only a univariate contribution, controlled by \eqref{charge}. For a marked source combine its entire allowed normalized root cost with its own $\log a(B_i)$. The sum is $h(B_i)$, again at most its site count times $\log6$. The discarded and marked parts together cost at most $\theta n\log 6$.

For the remaining sources the matrix $B_i$ at $s=0$ has lower row $(I,0)$ and is invertible. Thus $a(B_i)=|\det(I-R_i)|$. These factors make up part of the singular product of the complete permutation difference $I-R$. Let $o$ be the order of $r$ in the actual finite image. All cycles have length $o$ and the total nonzero singular product is $o^{n/o}$. For $0<x\le1$ at most $2n\arcsin(x/2)/\pi\le nx/2$ singular values are positive and less than $x$, by the explicit list $2|\sin(\pi j/o)|$ on each cycle.
 The negative log parts of the omitted positive values sum to at most
\[
          n\int_0^\infty \min(\theta,e^{-t}/2)\,dt
           = n\theta(1+\log(1/(2\theta)))
\]
for $0<\theta\le1/2$, and zero at $\theta=0$.
Indeed $I-R$ has the same orthogonal character decomposition as the ambient space, with a further splitting by layers. The eligible layers are invertible for this difference. The other summands account for at most $\theta n$ singular values, including zeros, so omitting them can increase the logarithm of the positive product by at most the displayed bound. Use the continuous extension at $\theta=0$ below.

Finally fix the data of one eligible ordinary source. For a nonzero root $\lambda$ of its layer with $|\lambda|<1$, the weight
\[
             b_{i,\lambda}=
             v_{s-\lambda}\Delta(B_i)\log(1/|\lambda|)
\]
is now fixed. If $E$ denotes retention of the block, we have
\[
 \ex\big[{\bf1}_E{\bf1}_{\rm failure} b_{i,\lambda}
                \mid d,c_i,g_i,g_{i+1}\big]\le
                   \varepsilon_m b_{i,\lambda}.
\]
Indeed drop the first indicator before using \eqref{eq:fail}. We never condition on retention. Sum over the roots and sources and multiply the average by the total number of characters. Enlarging the sum of nonnegative weights to all layers gives at most $\varepsilon_m n\log2$ by Lemma~\ref{alllayers}. These sums are finite before taking any limit. Combining the estimates proves
\begin{equation}\label{bound}
 \frac{\Mah(\Delta(M))}{n}
 \le \frac{\log o}{o}
       +\theta\left(1+\log\frac{3}{\theta}\right)
       +\varepsilon_m\log 2 .
\end{equation}

\begin{proof}[Conclusion of Proposition~\ref{prop}]
Choose $b,D$ at the given finite quotient. Given a positive error, choose an upper bound on $\theta$ small enough for the middle term. At fixed old data let $m$ be sufficiently large, then $L$ sufficiently large at that $m$ for the horizontal and layer exclusions and for the last term by \eqref{eq:fail}. This is possible because the two terms of \eqref{eq:fail} tend, at fixed $m$ as $L$ grows, to $D/\sqrt m$ and $2q/(\kappa\sqrt m)$. Also $o\ge L$, since projection of $r$ to its base component at the zeroth vertical generator has order $L$. Choose $N$ last for generic propagation. This makes \eqref{bound} arbitrarily small.

After all these choices, apply Lemma~\ref{box} with sufficiently large $2$-power widths $l$. This adds an arbitrarily small error. The joint image still projects onto $P$, is a $2$-group, and has order at least $l^2$ by the two independent coordinate characters in \eqref{presentation}. This proves the proposition and completes the construction.
\end{proof}

\begin{remark}
The contradiction would require only a fixed gap, even if some terms in the upper estimate could not be made arbitrarily small. For example $o\ge64$, $\theta\le1/64$, $\varepsilon_m\le0.30$ give an upper bound below $0.371$ before taking the final box. The four-cusp bound $V\ge2v_8$ in \cite[Theorem 4.3]{yo}, with $v_8$ the volume of the regular ideal octahedron, gives $V/(6\pi)>0.38$. This estimate is an optional check. The proof of Proposition~\ref{prop} only needs the parameter limits.
\end{remark}